\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=primary,citecolor=primary,urlcolor=primary]{hyperref}

\definecolor{primary}{RGB}{24,78,119}
\definecolor{accent}{RGB}{168,50,50}
\definecolor{softbg}{RGB}{240,245,250}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\w}{\mathbf{w}}
\newcommand{\wA}{\mathbf{w}_A}
\newcommand{\wB}{\mathbf{w}_B}
\newcommand{\whA}{\widehat{\mathbf{w}}_A}
\newcommand{\mean}[1]{\overline{#1}}
\newcommand{\Om}{\Omega}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\title{Sharp Annular Velocity Estimates and Vorticity Bounds for the Plane Steady Navier--Stokes Equations}
\author{Mingyang Wu\\[3pt]
  \small Shandong University of Science and Technology\\
  \small \href{mailto:mingyangwu2024@163.com}{mingyangwu2024@163.com}\\
  \small ORCID \href{https://orcid.org/0009-0004-1620-5286}{0009-0004-1620-5286}}
\date{}
\hypersetup{
  pdftitle={Sharp Annular Velocity Estimates and Vorticity Bounds for the Plane Steady Navier--Stokes Equations},
  pdfauthor={Mingyang Wu}
}

\begin{document}

\maketitle

\begin{abstract}
We study circle means of finite-Dirichlet-energy solutions of the two-dimensional steady Navier--Stokes equations. Let $D$ and $D_\omega$ be the Dirichlet and vorticity energies on an annulus with inner radius $r_1$, and let $\mu=(r_1m)^{-1}$, where $m$ is the maximum magnitude of the circle-mean velocity. We bound the squared increment of the circle-mean velocity by a constant times
\[
  D_\omega\left[\ln\!\left(2+\frac{D}{D_\omega}\right)
  +\ln\!\left(2+\frac{\mu}{\sqrt{2+D/D_\omega}}\right)\right].
\]
This replaces the product of logarithms in the annular estimate of Korobkov and Zhuang. When $\mu\le\sqrt{2+D/D_\omega}$, the disk-type bound holds on the annulus. Separate families show that neither logarithm can be replaced by a function of smaller order while the other term is kept fixed.

After adding half the circle-wise velocity variance to the mean pressure, we bound its increment by $(2\pi)^{-1}\sqrt{D_\omega D}$. A fixed-profile cubic strain family shows sharpness of this energy dependence. In the asymptotic setting of the second basic estimate, we obtain a pressure bound and a hybrid velocity estimate. Finally, we extend the disk sharpness construction to harmonic strains $\operatorname{Re} z^n$ for every $n\ge3$ and obtain simultaneous lower bounds on disks and concentric annuli.
\end{abstract}



\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction and main results}

Consider the stationary incompressible Navier--Stokes system in a planar domain $\Omega \subset \R^2$:
\begin{equation}\label{eq:NS}
  -\Delta \w + (\w \cdot \nabla)\w + \nabla p = 0, \qquad \dv \w = 0,
\end{equation}
where $\w = (u,v)$ is the velocity field, $p$ is the scalar pressure, and $\omega := \partial_y u - \partial_x v$ is the scalar vorticity (following the sign convention of \cite{GW78,KR23,KZ26a,KZ26b}). We study $D$-solutions, i.e., solutions with finite Dirichlet integral. For $0 \le r_1 < r_2$, we write
\[
  B_r := \{z \in \R^2 : |z| < r\}, \qquad
  S_r := \{|z| = r\}, \qquad
  \Om_{r_1,r_2} := \{r_1 < |z| < r_2\},
\]
and denote the circle mean of a function $f$ on $S_r$ by $\mean{f}(r) := \frac{1}{2\pi r}\int_{S_r} f\,ds$ (with $\mean{f}(0):=f(0)$). On $\Om_{r_1,r_2}$, the Dirichlet integral and vorticity energy are
\begin{equation}\label{eq:energies}
  D = D(r_1,r_2) := \int_{\Om_{r_1,r_2}} |\nabla \w|^2, \qquad
  D_\omega = D_\omega(r_1,r_2) := \int_{\Om_{r_1,r_2}} |\omega|^2.
\end{equation}

Because the critical Sobolev embedding $\dot{H}^1(\R^2) \hookrightarrow L^\infty(\R^2)$ fails in two dimensions, controlling the drift $|\mean{\w}(r_2) - \mean{\w}(r_1)|$ of circle means has been central to the theory of plane exterior flows since Leray~\cite{Ler33}, Gilbarg--Weinberger~\cite{GW74,GW78}, and Amick~\cite{Ami88}. For general $W^{1,2}$ functions, Cauchy--Schwarz yields only the conformal-capacity bound
\begin{equation}\label{eq:capacity}
  |\mean{f}(r_2) - \mean{f}(r_1)| \le \left(\frac{1}{2\pi}\ln\frac{r_2}{r_1}\right)^{\!1/2} \|\nabla f\|_{L^2(\Om_{r_1,r_2})},
\end{equation}
and for divergence-free fields the exact identity \cite{GW78,Saz99,KZ26a}
\begin{equation}\label{eq:vort-mean}
  \mean{\w}(\rho_1) - \mean{\w}(\rho_2) = \frac{1}{2\pi}\int_{\Om_{\rho_1,\rho_2}} \frac{\omega(z)\,z^\perp}{|z|^2}\,dz, \qquad z^\perp = (-y,x),
\end{equation}
gives the vorticity capacity bound
\begin{equation}\label{eq:vort-capacity}
  |\mean{\w}(\rho_2) - \mean{\w}(\rho_1)| \le \left(\frac{1}{2\pi}\ln\frac{\rho_2}{\rho_1}\right)^{\!1/2} \|\omega\|_{L^2(\Om_{\rho_1,\rho_2})}.
\end{equation}
Over the past few years, a sequence of ``basic estimates'' \cite{GKR23,KR23,KR25,KZ26a} showed how the Navier--Stokes structure eliminates or replaces the geometric logarithm $\ln(r_2/r_1)$:
\begin{itemize}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item \emph{First basic estimate (annuli, \cite{GKR23,KR23}):} For any $D$-solution in $\Om_{r_1,r_2}$,
  \begin{equation}\label{eq:first-basic}
    |\mean{\w}(r_2) - \mean{\w}(r_1)| \le C \sqrt{\ln(2+\mu)\,D}, \qquad \mu := \frac{1}{r_1 m}, \quad m := \max_{r\in[r_1,r_2]} |\mean{\w}(r)|.
  \end{equation}
  \item \emph{Vorticity estimate in a disk \cite[Theorem~4]{KZ26a}:} For any $D$-solution in $B_R$ and $0 \le r_1 < r_2 \le R$,
  \begin{equation}\label{eq:disk-vort}
    |\mean{\w}(r_2) - \mean{\w}(r_1)| \le C \sqrt{\ln\!\left(2 + \frac{D}{D_\omega}\right) D_\omega}.
  \end{equation}
  \item \emph{Vorticity estimate in an annulus \cite[Theorem~5]{KZ26a}:} For any $D$-solution in $\Om_{r_1,r_2}$,
  \begin{equation}\label{eq:annulus-vort-old}
    |\mean{\w}(r_2) - \mean{\w}(r_1)| \le C \sqrt{\ln(2+\mu)\ln\!\left(2 + \frac{D}{D_\omega}\right) D_\omega}.
  \end{equation}
\end{itemize}
In \cite{KZ26b}, Korobkov and Zhuang proved that \eqref{eq:disk-vort} is sharp: using the monkey-saddle strain $\psi_A = \RePart z^3$ and the $\alpha$-independent existence theorem of \cite{KZ26a}, they constructed exact solutions in $B_1$ with $c \le D_{\omega,k} \le 1$, $D_k/D_{\omega,k} \to \infty$, and $|\mean{\w}_k(1) - \w_k(0)| \ge c\sqrt{\ln(2+D_k/D_{\omega,k})D_{\omega,k}}$. They concluded \cite{KZ26b} with two open questions:
\begin{description}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[(Q1)] \emph{Annuli:} Is the multiplicative factor $\ln(2+\mu)\ln(2+D/D_\omega)$ in \eqref{eq:annulus-vort-old} sharp?
  \item[(Q2)] \emph{Asymptotic regime:} Is there a vorticity version of the second basic estimate $|\w_0 - \w_\infty| \le C D_*/m$ in which $D_*$ is partly replaced by the vorticity energy?
\end{description}

\subsection{Additive annular estimate}

Our first main result resolves (Q1) in the negative and strictly strengthens \eqref{eq:annulus-vort-old} to an additive logarithmic bound.

\begin{theorem}[Optimal additive annular estimate]\label{thm:annulus}
There exists a universal constant $C > 0$ such that for every $D$-solution $\w$ of \eqref{eq:NS} in an annulus $\Om_{r_1,r_2}$ ($0 < r_1 < r_2$), with $D, D_\omega$ defined by \eqref{eq:energies}, $m := \max_{r\in[r_1,r_2]} |\mean{\w}(r)|$, and $\mu := (r_1 m)^{-1}$,
\begin{equation}\label{eq:annulus-sharp}
  |\mean{\w}(r_2) - \mean{\w}(r_1)|
  \le C \sqrt{\left[\ln\!\left(2 + \frac{D}{D_\omega}\right)
  + \ln\!\left(2 + \frac{\mu}{\sqrt{2 + D/D_\omega}}\right)\right] D_\omega},
\end{equation}
with the convention that the right-hand side vanishes when $D_\omega = 0$ or $m = 0$. In particular,
\begin{equation}\label{eq:annulus-additive}
  |\mean{\w}(r_2) - \mean{\w}(r_1)|
  \le C' \sqrt{\left(\ln(2+\mu) + \ln\!\left(2 + \frac{D}{D_\omega}\right)\right) D_\omega}
\end{equation}
for a universal constant $C' > 0$.
\end{theorem}

The improvement from the product $\ln(2+\mu)\ln(2+D/D_\omega)$ in \eqref{eq:annulus-vort-old} to the sum in \eqref{eq:annulus-additive} is strict whenever both $\mu \to \infty$ and $D/D_\omega \to \infty$. Moreover, \eqref{eq:annulus-sharp} gives a sufficient condition for the disk-type bound. When the ratio $D/D_\omega$ dominates $\mu^2$, the bound can be written independently of $\mu$.

\begin{corollary}[Threshold disappearance of $\mu$ in annuli]\label{cor:threshold}
Under the hypotheses of Theorem~\ref{thm:annulus}, suppose $D_\omega>0$ and $m>0$. If $\mu \le \sqrt{2 + D/D_\omega}$ (equivalently, $D/D_\omega \ge \mu^2 - 2$), then
\[
  |\mean{\w}(r_2) - \mean{\w}(r_1)| \le C \sqrt{\ln\!\left(2 + \frac{D}{D_\omega}\right) D_\omega},
\]
with a universal constant $C$, without requiring $\w$ to extend to the disk $B_{r_2}$.
\end{corollary}

The proof of Theorem~\ref{thm:annulus} separates the annulus into layers. Splitting $\Om_{r_1,r_2}$ into two outer layers of logarithmic thickness $\ln\lambda = \frac{1}{2}\ln(2+D/D_\omega)$ and a middle annulus $\Om_{r_*,r_{**}}$ ($r_* = \lambda r_1$, $r_{**} = \lambda^{-1}r_2$), we show by an exact Laurent-series calculation that the Dirichlet integral of the holomorphic part $\wA$ decays by a factor $\le \frac{4}{3}\lambda^{-2}$, reducing $D(r_*,r_{**})$ to at most $\frac{22}{3}D_\omega$. A dichotomy on the size of $m$ relative to $\sqrt{\ln(2+D/D_\omega)D_\omega}$ then guarantees that either $|\mean{\w}(r_2)-\mean{\w}(r_1)| \le 2m$ is already bounded by the outer-layer term, or the middle-annulus maximum $m_* = \max_{[r_*,r_{**}]}|\mean{\w}|$ satisfies $m_* \ge \frac{1}{2}m$, which together with $r_* = \lambda r_1$ forces $\mu_* = (r_* m_*)^{-1} \le 2\lambda^{-1}\mu$. Applying the first basic estimate \eqref{eq:first-basic} on $\Om_{r_*,r_{**}}$ yields \eqref{eq:annulus-sharp} directly, avoiding the lossy multiplication of logarithms.

\subsection{Pressure and asymptotic velocity estimates}

Gilbarg and Weinberger's classical pressure estimate \cite{GW78} states that $|\mean{p}(r_2) - \mean{p}(r_1)| \le \frac{1}{2\pi} D$ for any $D$-solution in $\Om_{r_1,r_2}$. This bound cannot vanish as $D_\omega \to 0$: for a pure irrotational flow ($\omega \equiv 0$), Bernoulli's law $p + \frac{1}{2}|\w|^2 = \mathrm{const}$ implies $\mean{p}(r_2) - \mean{p}(r_1) = -\frac{1}{2}(\mean{|\w|^2}(r_2) - \mean{|\w|^2}(r_1))$, which can be of order $D$. However, compensating $\mean{p}(r)$ by the kinetic variance on $S_r$ isolates the vorticity contribution completely.

\begin{theorem}[Vorticity-refined Gilbarg--Weinberger estimate and sharpness]\label{thm:pressure}
Let $(\w,p)$ be a $D$-solution of \eqref{eq:NS} in $\Om_{r_1,r_2}$ ($0 < r_1 < r_2$), and define the variance-adjusted circle-mean pressure
\begin{equation}\label{eq:p-tilde}
  \widetilde{p}(r) := \mean{p}(r) + \frac{1}{2}\mean{|\w - \mean{\w}(r)|^2}(r) = \mean{\Phi}(r) - \frac{1}{2}|\mean{\w}(r)|^2,
\end{equation}
where $\Phi := p + \frac{1}{2}|\w|^2$ is the Bernoulli head. Then:
\begin{enumerate}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[\emph{(i)}] $\widetilde{p} \in W^{1,1}(r_1,r_2) \hookrightarrow C([r_1,r_2])$, and for all $r_1 \le \rho_1 < \rho_2 \le r_2$,
  \begin{equation}\label{eq:p-identity}
    \widetilde{p}(\rho_2) - \widetilde{p}(\rho_1)
    = -\frac{1}{2\pi}\int_{\Om_{\rho_1,\rho_2}}
      \frac{\omega(z)\,\bigl((\w(z) - \mean{\w}(|z|))\cdot e_\theta\bigr)}{|z|}\,dz,
  \end{equation}
  where $e_\theta = z^\perp/|z|$. Consequently,
  \begin{equation}\label{eq:p-bound}
    |\widetilde{p}(r_2) - \widetilde{p}(r_1)| \le \frac{1}{2\pi}\sqrt{D_\omega D}.
  \end{equation}
  \item[\emph{(ii)}] \emph{(Sharpness)} The geometric mean $\sqrt{D_\omega D}$ in \eqref{eq:p-bound} is optimal: there exist a universal constant $c > 0$ and a family of exact solutions $(\w_\alpha, p_\alpha) \in C^\infty(B_1) \cap C(\overline{B}_1)$ of \eqref{eq:NS} for $\alpha \ge \alpha_0$ such that $c \le D_{\omega,\alpha} \le 1$, $D_\alpha \asymp \alpha^2 \to \infty$, and
  \begin{equation}\label{eq:p-sharp}
    |\widetilde{p}_\alpha(1) - \widetilde{p}_\alpha(0)| \ge c\sqrt{D_{\omega,\alpha} D_\alpha}.
  \end{equation}
  In particular, $\sqrt{D_\omega D}$ cannot be replaced by $D_\omega^\theta D^{1-\theta}$ for any $\theta > \frac{1}{2}$.
\end{enumerate}
\end{theorem}

In the asymptotic regime of the second basic estimate \cite{GKR23,KR23}, where the velocity is nearly constant on the boundary circles $S_{r_{1k}}$ and $S_{r_{2k}}$, the variance terms vanish in the limit and $\mu_k = (r_{1k}m_k)^{-1} \to 0$ when the limiting boundary speeds are not both zero. Combining Theorem~\ref{thm:annulus}, Theorem~\ref{thm:pressure}, and the second basic estimate yields the following partial answer to (Q2).

\begin{corollary}[Asymptotic vorticity bounds]\label{cor:asymptotic}
Let $\w_k$ be $D$-solutions of \eqref{eq:NS} in $\Om_{r_{1k},r_{2k}}$ with $r_{1k} \to \infty$ and $r_{2k}/r_{1k} \to \infty$. Assume there exist vectors $\w_0, \w_\infty \in \R^2$ such that $\max_{S_{r_{1k}}}|\w_k - \w_0| \to 0$ and $\max_{S_{r_{2k}}}|\w_k - \w_\infty| \to 0$, and that the limits $D_* := \lim_{k\to\infty} D_k < \infty$ and $D_{\omega,*} := \lim_{k\to\infty} D_{\omega,k}$ exist. Set $m := \max\{|\w_0|,|\w_\infty|\}$. Then:
\begin{enumerate}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[\emph{(i)}] $\limsup_{k\to\infty} |\mean{p}_k(r_{2k}) - \mean{p}_k(r_{1k})| \le \frac{1}{2\pi}\sqrt{D_{\omega,*} D_*}$.
  \item[\emph{(ii)}] If $m > 0$, then
  \begin{equation}\label{eq:hybrid-asymp}
    |\w_0 - \w_\infty| \le C \min\!\left\{\frac{D_*}{m},\; \sqrt{\ln\!\left(2 + \frac{D_*}{D_{\omega,*}}\right) D_{\omega,*}}\right\}.
  \end{equation}
  The second entry of the minimum is defined by continuity as zero when $D_{\omega,*}=0$. In particular, $D_{\omega,*} = 0$ forces $\w_0 = \w_\infty$ even when $D_* > 0$.
\end{enumerate}
\end{corollary}

As we show in Remark~\ref{rem:boundary-layer}, high-frequency harmonic boundary layers $\varepsilon_k (r_{1k}/z)^{N_k}$ with $\varepsilon_k \to 0$ and $N_k\varepsilon_k^2 = 1$ genuinely realize $D_{\omega,*} = 0 < D_*$ under the hypotheses of Corollary~\ref{cor:asymptotic}, confirming that the vorticity refinement in (i)--(ii) is non-vacuous.

\subsection{Sharpness for higher harmonic strains}

Remark~22 of \cite{KZ26b} suggested without proof that the sharpness construction should extend from the monkey saddle $\psi_A = \RePart z^3$ to every higher harmonic $\psi_A^{(n)} = \RePart z^n$ ($n \ge 3$). Our third main result gives a quantitative construction for all $n \ge 3$, sharpens the freezing exponent (reducing $N=32$ to $N=24$ for $n=3$ and improving the explicit constant), and establishes uniform saturation on concentric annuli $\Om_{r_1,1}$ for all $r_1 \in [0, t_0^{1/n}]$.

\begin{theorem}[Multi-harmonic and annular sharpness]\label{thm:multiharmonic}
For every integer $n \ge 3$, there exist an explicit constant $c_n > 0$ with
\begin{equation}\label{eq:cn-explicit}
  c_n := \frac{3\cos(\pi/(2n))}{20\pi^{3/2}} \frac{\sqrt{n-2}}{n^{3/2}\sqrt{16n+1}},
\end{equation}
a threshold $\tau_n \in (0, 2^{-8}]$, and a family of exact solutions $\w_{n,t_0} \in C^\infty(B_1) \cap C(\overline{B}_1)$ of \eqref{eq:NS} indexed by $t_0 \in (0,\tau_n]$ (built from the $n$-fold strain $\psi_A^{(n)} = \RePart z^n$ with amplitude $\alpha = t_0^{-8n}$) such that, setting $D(r_1,1) := \int_{\Om_{r_1,1}}|\nabla \w_{n,t_0}|^2$ and $D_\omega(r_1,1) := \int_{\Om_{r_1,1}}|\omega_{n,t_0}|^2$:
\begin{enumerate}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[\emph{(i)}] For every $r_1 \in [0, t_0^{1/n}]$,
  \[
    \frac{3(n-2)}{10\pi n}\,C_*^2 \le D_\omega(r_1,1) \le 1,
    \qquad
    \frac{D(r_1,1)}{D_\omega(r_1,1)} \ge \frac{\pi n^2(n-1)}{2}\,t_0^{-16n} \longrightarrow \infty \quad (t_0 \to 0^+).
  \]
  \item[\emph{(ii)}] Simultaneously for every $r_1 \in [0, t_0^{1/n}]$,
  \begin{equation}\label{eq:multi-sharp}
    |\mean{\w}_{n,t_0}(1) - \mean{\w}_{n,t_0}(r_1)|
    \ge c_n \sqrt{\ln\!\left(2 + \frac{D(r_1,1)}{D_\omega(r_1,1)}\right) D_\omega(r_1,1)}.
  \end{equation}
\end{enumerate}
In particular, for $n=3$, $c_3 = (280\pi^{3/2})^{-1}$ improves upon the constant $c_1 = (40\sqrt{65}\pi^{3/2})^{-1}$ of \cite{KZ26b}.
\end{theorem}

\begin{corollary}[Separate sharpness of the logarithmic terms]\label{cor:additive-sharp}
Let $\Lambda : [2,\infty) \to (0,\infty)$ satisfy $\Lambda(s)/\ln s \to 0$ as $s \to \infty$. Then neither of the two logarithmic terms in \eqref{eq:annulus-sharp} can be replaced by $\Lambda$: there is no universal constant $C$ such that either
\begin{equation}\label{eq:no-weaken-1}
  |\mean{\w}(r_2)-\mean{\w}(r_1)| \le C\sqrt{\left[\Lambda\!\left(2+\frac{D}{D_\omega}\right) + \ln\!\left(2+\frac{\mu}{\sqrt{2+D/D_\omega}}\right)\right] D_\omega}
\end{equation}
or
\begin{equation}\label{eq:no-weaken-2}
  |\mean{\w}(r_2)-\mean{\w}(r_1)| \le C\sqrt{\left[\ln\!\left(2+\frac{D}{D_\omega}\right) + \Lambda\!\left(2+\frac{\mu}{\sqrt{2+D/D_\omega}}\right)\right] D_\omega}
\end{equation}
holds for all $D$-solutions of \eqref{eq:NS} in arbitrary annuli $\Om_{r_1,r_2}$.
\end{corollary}

Table~\ref{tab:state} summarizes the updated landscape of basic estimates for plane steady flows.

\begin{table}[!htbp]
\centering
\caption{Bounds for increments of circle means in plane steady flow.}
\label{tab:state}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.15cm}@{}}
\toprule
Estimate & Setting & Bound for increment & Scope \\
\midrule
Capacity \eqref{eq:capacity} & $W^{1,2}$, annulus & $(\frac{1}{2\pi}\ln\frac{r_2}{r_1})^{1/2}D^{1/2}$ & Sharp ($f = \ln|z|$) \\
Gilbarg--Weinberger \cite{GW78} & $D$-sol., annulus & $|\mean{p}(r_2)-\mean{p}(r_1)| \le \frac{1}{2\pi}D$ & No logarithm \\
\textbf{Theorem~\ref{thm:pressure}} & $D$-sol., annulus & $|\widetilde{p}(r_2)-\widetilde{p}(r_1)| \le \frac{1}{2\pi}\sqrt{D_\omega D}$ & \textbf{Sharp (Thm.~\ref{thm:pressure}(ii))} \\
First basic \eqref{eq:first-basic} \cite{GKR23} & $D$-sol., annulus & $C\sqrt{\ln(2+\mu)\,D}$ & Sharp \cite{FS67,KR21} \\
Second basic \cite{GKR23} & $r_{1k}\to\infty$, $r_{2k}/r_{1k}\to\infty$ & $C D_*/m$ and \eqref{eq:hybrid-asymp} & Linear in $D_*$; (Q2) partial \\
Disk ``unbelievable'' \cite{KR25} & $D$-sol., disk & $C\sqrt{D}$ & No logarithm \\
Disk vorticity \eqref{eq:disk-vort} \cite{KZ26a} & $D$-sol., disk & $C\sqrt{\ln(2+D/D_\omega)\,D_\omega}$ & Sharp: \cite{KZ26b}, \textbf{Thm.~\ref{thm:multiharmonic}} \\
Annulus vorticity \eqref{eq:annulus-vort-old} \cite{KZ26a} & $D$-sol., annulus & $C\bigl[\ln(2+\mu)\ln(2+D/D_\omega)\,D_\omega\bigr]^{1/2}$ & \textbf{Not sharp (Thm.~\ref{thm:annulus})} \\
\textbf{Theorem~\ref{thm:annulus}} & $D$-sol., annulus & Additive bound \eqref{eq:annulus-sharp} & Separate sharpness (Cor.~\ref{cor:additive-sharp}) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Proof of the annular velocity estimate}

Throughout this section we identify a real vector field $\w = (u,v)$ with the complex-valued function $\w = u - iv$, so that $2\partial_{\bar z}\w = (\partial_x u + \partial_y v) + i(\partial_y u - \partial_x v)$ and $|\nabla u|^2 + |\nabla v|^2 = 2(|\partial_z\w|^2 + |\partial_{\bar z}\w|^2)$.

\begin{lemma}[Cauchy--Pompeiu decomposition and Laurent $L^2$-decay]\label{lem:laurent}
Let $\w \in W^{1,2}(\Om_{r_1,r_2})$ be a divergence-free vector field in $\Om_{r_1,r_2}$ ($0 < r_1 < r_2$) with $D = \int_{\Om_{r_1,r_2}} |\nabla\w|^2 < \infty$ and $D_\omega = \int_{\Om_{r_1,r_2}} |\omega|^2 > 0$. Set $\lambda := \sqrt{2 + D/D_\omega} \ge \sqrt{2}$, and assume $r_2/r_1 > \lambda^2$. Put $r_* := \lambda r_1$ and $r_{**} := \lambda^{-1} r_2$. Then $r_1 < r_* < r_{**} < r_2$, and
\begin{equation}\label{eq:mid-energy}
  D(r_*, r_{**}) = \int_{\Om_{r_*,r_{**}}} |\nabla\w|^2 \le \frac{22}{3}\,D_\omega.
\end{equation}
\end{lemma}

\begin{proof}
Extend $\omega$ by zero outside $\Om_{r_1,r_2}$ to a compactly supported function in $L^2(\R^2)$, and define its Cauchy transform
\[
  \wB(z) := \frac{1}{2\pi i}\int_{\Om_{r_1,r_2}} \frac{\omega(\zeta)}{\zeta - z}\,d\zeta.
\]
By the $L^2$-isometry of the Beurling transform \cite{AIM09} (see also \cite[Lemma~11]{KZ26a}), $\wB \in W^{1,2}_{\mathrm{loc}}(\R^2)$ satisfies $\partial_{\bar z}\wB = \frac{i}{2}\omega\,\mathbf{1}_{\Om_{r_1,r_2}}$ in $\mathcal{D}'(\R^2)$ and
\begin{equation}\label{eq:wB-iso}
  \|\nabla\wB\|_{L^2(\R^2)}^2 = \|\omega\|_{L^2(\Om_{r_1,r_2})}^2 = D_\omega.
\end{equation}
Define $\wA := \w - \wB$ on $\Om_{r_1,r_2}$. Since $\dv\w = 0$ and $\partial_y u - \partial_x v = \omega$, we have $\partial_{\bar z}\wA = \frac{i}{2}\omega - \frac{i}{2}\omega = 0$ in $\mathcal{D}'(\Om_{r_1,r_2})$. By Weyl's lemma, $\wA$ is holomorphic in $\Om_{r_1,r_2}$, and
\begin{equation}\label{eq:wA-total}
  \|\nabla\wA\|_{L^2(\Om_{r_1,r_2})}^2 \le 2\|\nabla\w\|_{L^2(\Om_{r_1,r_2})}^2 + 2\|\nabla\wB\|_{L^2(\Om_{r_1,r_2})}^2 \le 2(D + D_\omega).
\end{equation}

Expand the single-valued holomorphic function $\wA$ in its Laurent series on $\Om_{r_1,r_2}$:
\[
  \wA(z) = \sum_{k=-\infty}^{\infty} c_k z^k, \qquad \wA'(z) = \sum_{k\neq 0} k c_k z^{k-1}.
\]
Because $\partial_{\bar z}\wA = 0$, we have $|\nabla\wA(z)|^2 = 2|\wA'(z)|^2$. For any $r_1 < a < b < r_2$, Parseval's identity on each circle $S_r$ and Tonelli's theorem give
\begin{align*}
  \int_{\Om_{a,b}} |\nabla\wA|^2
  &= 2 \int_a^b \left(\int_0^{2\pi} \left|\sum_{k\neq 0} k c_k r^{k-1} e^{i(k-1)\theta}\right|^2 d\theta\right) r\,dr \\
  &= 4\pi \sum_{k\neq 0} k^2 |c_k|^2 \int_a^b r^{2k-1}\,dr \\
  &= 2\pi \sum_{k=1}^\infty k |c_k|^2 (b^{2k} - a^{2k})
   + 2\pi \sum_{j=1}^\infty j |c_{-j}|^2 (a^{-2j} - b^{-2j}).
\end{align*}
Letting $a \downarrow r_1$ and $b \uparrow r_2$ by monotone convergence yields the same formula on $\Om_{r_1,r_2}$.

Now set $a = r_* = \lambda r_1$ and $b = r_{**} = \lambda^{-1} r_2$. Since $r_1/r_2 < \lambda^{-2}$ and $\lambda \ge \sqrt{2}$, for every integer $k \ge 1$ we have
\[
  \frac{r_{**}^{2k} - r_*^{2k}}{r_2^{2k} - r_1^{2k}}
  \le \frac{r_{**}^{2k}}{r_2^{2k}(1 - (r_1/r_2)^{2k})}
  = \frac{\lambda^{-2k}}{1 - (r_1/r_2)^{2k}}
  \le \frac{\lambda^{-2k}}{1 - \lambda^{-4k}}
  = \frac{1}{\lambda^{2k} - \lambda^{-2k}}.
\]
Because $k \mapsto \lambda^{2k} - \lambda^{-2k}$ is strictly increasing for $\lambda > 1$,
\[
  \frac{r_{**}^{2k} - r_*^{2k}}{r_2^{2k} - r_1^{2k}}
  \le \frac{\lambda^{-2}}{1 - \lambda^{-4}}
  \le \frac{4}{3}\lambda^{-2},
\]
where the last inequality uses $\lambda^{-4} \le \frac{1}{4}$. Identically, for every integer $j \ge 1$,
\[
  \frac{r_*^{-2j} - r_{**}^{-2j}}{r_1^{-2j} - r_2^{-2j}}
  \le \frac{r_*^{-2j}}{r_1^{-2j}(1 - (r_1/r_2)^{2j})}
  = \frac{\lambda^{-2j}}{1 - (r_1/r_2)^{2j}}
  \le \frac{4}{3}\lambda^{-2}.
\]
Summing over all $k \ge 1$ and $j \ge 1$ and applying \eqref{eq:wA-total} gives
\[
  \int_{\Om_{r_*,r_{**}}} |\nabla\wA|^2
  \le \frac{4}{3}\lambda^{-2} \int_{\Om_{r_1,r_2}} |\nabla\wA|^2
  \le \frac{8}{3}\cdot\frac{D + D_\omega}{2 + D/D_\omega}
  < \frac{8}{3} D_\omega.
\]
Finally, combining this with \eqref{eq:wB-iso} yields
\[
  \int_{\Om_{r_*,r_{**}}} |\nabla\w|^2
  \le 2\int_{\Om_{r_*,r_{**}}} |\nabla\wA|^2 + 2\int_{\Om_{r_*,r_{**}}} |\nabla\wB|^2
  \le \frac{16}{3}D_\omega + 2D_\omega = \frac{22}{3}D_\omega. \qedhere
\]
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.9, >=stealth]
  \draw[->, thick] (0,0) -- (14.4,0) node[above left] {$\ln |z|$};
  \foreach \x/\lbl in {0.6/$\ln r_1$, 4.0/$\ln r_*$, 10.2/$\ln r_{**}$, 13.6/$\ln r_2$} {
    \draw[thick] (\x,0.12) -- (\x,-0.12) node[below=2pt] {\lbl};
  }
  \fill[accent!16] (0.6,0.28) rectangle (4.0,1.25);
  \draw[accent!70, thick] (0.6,0.28) rectangle (4.0,1.25);
  \node[align=center, font=\scriptsize] at (2.3,0.76) {Cauchy--Schwarz \eqref{eq:vort-capacity}\\[2pt]$\le (4\pi)^{-1/2}E$};
  \fill[primary!14] (4.0,0.28) rectangle (10.2,1.25);
  \draw[primary!75, thick] (4.0,0.28) rectangle (10.2,1.25);
  \node[align=center, font=\scriptsize] at (7.1,0.76) {Laurent decay: $D(r_*,r_{**}) \le \frac{22}{3}D_\omega$\\[2pt]First basic est.: $C\sqrt{\ln(2+\mu_*)\,D_\omega}$};
  \fill[accent!16] (10.2,0.28) rectangle (13.6,1.25);
  \draw[accent!70, thick] (10.2,0.28) rectangle (13.6,1.25);
  \node[align=center, font=\scriptsize] at (11.9,0.76) {Cauchy--Schwarz \eqref{eq:vort-capacity}\\[2pt]$\le (4\pi)^{-1/2}E$};
  \draw[<->, accent] (0.6,1.52) -- (4.0,1.52) node[midway, above, font=\scriptsize] {$\ln\lambda = \frac{1}{2}\ln(2+D/D_\omega)$};
  \draw[<->, primary] (4.0,1.52) -- (10.2,1.52) node[midway, above, font=\scriptsize] {$m_* \ge \frac{1}{2}m \implies \mu_* \le 2\lambda^{-1}\mu$};
  \draw[<->, accent] (10.2,1.52) -- (13.6,1.52) node[midway, above, font=\scriptsize] {$\ln\lambda$};
\end{tikzpicture}
\caption{The three-scale annular decomposition in Theorem~\ref{thm:annulus}, with $E := \sqrt{\ln(2+D/D_\omega)D_\omega}$. Because the outer layers shift $\mean{\w}$ by at most $(4\pi)^{-1/2}E$, either $m \le E$ (closing the bound immediately) or $m_* \ge \frac{1}{2}m$ and $r_* = \lambda r_1$ yield $\mu_* \le 2\lambda^{-1}\mu$ on the middle annulus.}
\label{fig:three-scale}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:annulus} and Corollary~\ref{cor:threshold}]
If $D_\omega = 0$, then $\omega = 0$ a.e.\ in $\Om_{r_1,r_2}$, so \eqref{eq:vort-mean} implies $\mean{\w}(r_2) = \mean{\w}(r_1)$. If $m = 0$, then $\mean{\w}(r) \equiv 0$ on $[r_1,r_2]$ and again $|\mean{\w}(r_2) - \mean{\w}(r_1)| = 0$. Assume therefore that $D_\omega > 0$ and $m > 0$. Put
\[
  \lambda := \sqrt{2 + \frac{D}{D_\omega}} \ge \sqrt{2}, \qquad
  E := \sqrt{\ln\!\left(2 + \frac{D}{D_\omega}\right) D_\omega}.
\]

\emph{Case 1: $r_2/r_1 \le \lambda^2$.} By \eqref{eq:vort-capacity} directly on $\Om_{r_1,r_2}$,
\[
  |\mean{\w}(r_2) - \mean{\w}(r_1)|
  \le \left(\frac{1}{2\pi}\ln\frac{r_2}{r_1}\right)^{\!1/2} \sqrt{D_\omega}
  \le \frac{1}{\sqrt{2\pi}}\,E,
\]
which immediately yields \eqref{eq:annulus-sharp}.

\emph{Case 2: $r_2/r_1 > \lambda^2$.} Set $r_* := \lambda r_1$ and $r_{**} := \lambda^{-1} r_2$, so $r_1 < r_* < r_{**} < r_2$. By \eqref{eq:vort-capacity} on the two outer layers $\Om_{r_1,r_*}$ and $\Om_{r_{**},r_2}$, each of logarithmic thickness $\ln\lambda = \frac{1}{2}\ln(2+D/D_\omega)$, we have
\begin{align}
  |\mean{\w}(r) - \mean{\w}(r_*)| &\le \left(\frac{1}{2\pi}\ln\lambda\right)^{\!1/2}\sqrt{D_\omega} = \frac{1}{2\sqrt{\pi}}\,E \qquad \forall r \in [r_1, r_*], \label{eq:outer-left}\\
  |\mean{\w}(r) - \mean{\w}(r_{**})| &\le \frac{1}{2\sqrt{\pi}}\,E \qquad \forall r \in [r_{**}, r_2]. \label{eq:outer-right}
\end{align}

We now split according to the size of $m = \max_{r\in[r_1,r_2]}|\mean{\w}(r)|$:
\begin{itemize}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item \emph{Subcase 2a: $m \le E$.} Then trivially
  \[
    |\mean{\w}(r_2) - \mean{\w}(r_1)| \le |\mean{\w}(r_2)| + |\mean{\w}(r_1)| \le 2m \le 2E,
  \]
  which again gives \eqref{eq:annulus-sharp}.
  \item \emph{Subcase 2b: $m > E$.} Since $r \mapsto \mean{\w}(r)$ is continuous on $[r_1,r_2]$ (by \eqref{eq:capacity}), the maximum $m$ is attained at some $r_0 \in [r_1,r_2]$. Set $m_* := \max_{r\in[r_*,r_{**}]}|\mean{\w}(r)|$. If $r_0 \in [r_*,r_{**}]$, then $m_* = m$. If $r_0 \in [r_1,r_*]$, then \eqref{eq:outer-left} yields
  \[
    m_* \ge |\mean{\w}(r_*)| \ge |\mean{\w}(r_0)| - |\mean{\w}(r_0) - \mean{\w}(r_*)| \ge m - \frac{1}{2\sqrt{\pi}}E > \left(1 - \frac{1}{2\sqrt{\pi}}\right)m > \frac{1}{2}m.
  \]
  If $r_0 \in [r_{**},r_2]$, then \eqref{eq:outer-right} gives the same bound $m_* \ge |\mean{\w}(r_{**})| > \frac{1}{2}m$. Hence in all cases $m_* \ge \frac{1}{2}m > 0$, and therefore
  \[
    \mu_* := \frac{1}{r_* m_*} = \frac{1}{\lambda r_1 m_*} \le \frac{2}{\lambda r_1 m} = \frac{2\mu}{\sqrt{2 + D/D_\omega}}.
  \]
  Applying the first basic estimate \eqref{eq:first-basic} (with universal constant $C_3$) to the $D$-solution $\w$ on $\Om_{r_*,r_{**}}$ and using Lemma~\ref{lem:laurent}, we obtain
  \begin{align*}
    |\mean{\w}(r_{**}) - \mean{\w}(r_*)|
    &\le C_3 \sqrt{\ln(2 + \mu_*)\,D(r_*,r_{**})} \\
    &\le C_3 \sqrt{\frac{22}{3}\ln\!\left(2 + \frac{2\mu}{\sqrt{2+D/D_\omega}}\right) D_\omega}.
  \end{align*}
  Since $\ln(2 + 2s) \le 2\ln(2+s)$ for all $s \ge 0$, combining this with \eqref{eq:outer-left}--\eqref{eq:outer-right} by the triangle inequality gives
  \[
    |\mean{\w}(r_2) - \mean{\w}(r_1)|
    \le \frac{1}{\sqrt{\pi}}\,E + C_3\sqrt{\frac{44}{3}\ln\!\left(2 + \frac{\mu}{\sqrt{2+D/D_\omega}}\right) D_\omega},
  \]
  which implies \eqref{eq:annulus-sharp} with a universal constant $C$ (see Figure~\ref{fig:three-scale}).
\end{itemize}

To deduce \eqref{eq:annulus-additive}, observe that $\mu/\sqrt{2+D/D_\omega} \le \mu/\sqrt{2} < \mu$, so $\ln(2 + \mu/\sqrt{2+D/D_\omega}) \le \ln(2+\mu)$. For Corollary~\ref{cor:threshold}, if $\mu \le \sqrt{2+D/D_\omega}$, then $\ln(2 + \mu/\sqrt{2+D/D_\omega}) \le \ln 3 \le 2\ln(2 + D/D_\omega)$, absorbing the second term into the first.
\end{proof}

\section{Proofs of the pressure and asymptotic estimates}

\begin{lemma}[Radial derivative of the variance-adjusted pressure]\label{lem:p-deriv}
Let $(\w,p)$ be a smooth solution of \eqref{eq:NS} in $\Om_{r_1,r_2}$, and let $\widetilde{p}(r)$ be defined by \eqref{eq:p-tilde}. Then for every $r \in (r_1,r_2)$,
\begin{equation}\label{eq:p-prime}
  \widetilde{p}'(r) = -\frac{1}{2\pi r}\int_{S_r} \omega\,\bigl((\w - \mean{\w}(r))\cdot e_\theta\bigr)\,ds.
\end{equation}
\end{lemma}

\begin{proof}
For any smooth divergence-free field $\w=(u,v)$ with $\omega = \partial_y u - \partial_x v$, the Navier--Stokes system \eqref{eq:NS} in rotational form reads (see \cite[Lemma~12]{KZ26b})
\[
  \nabla\Phi = -\nabla^\perp\omega + \omega\w^\perp, \qquad \Phi = p + \frac{1}{2}|\w|^2, \quad \w^\perp = (-v,u), \quad \nabla^\perp\omega = (-\partial_y\omega,\partial_x\omega).
\]
Let $e_r = (\cos\theta,\sin\theta)$ and $e_\theta = (-\sin\theta,\cos\theta)$ denote the polar unit vectors, and write $w_\theta := \w\cdot e_\theta = -u\sin\theta + v\cos\theta$. Direct computation gives
\[
  (-\nabla^\perp\omega)\cdot e_r = (\partial_y\omega)\cos\theta - (\partial_x\omega)\sin\theta = \frac{1}{r}\partial_\theta\omega,
  \qquad
  (\omega\w^\perp)\cdot e_r = \omega(-v\cos\theta + u\sin\theta) = -\omega w_\theta.
\]
Hence $\partial_r\Phi = \frac{1}{r}\partial_\theta\omega - \omega w_\theta$. Averaging over $\theta \in [0,2\pi]$, the periodic $\partial_\theta\omega$ term integrates to zero, leaving
\begin{equation}\label{eq:Phi-prime}
  \frac{d}{dr}\mean{\Phi}(r) = -\frac{1}{2\pi r}\int_{S_r} \omega w_\theta\,ds.
\end{equation}
On the other hand, differentiating \eqref{eq:vort-mean} with respect to $\rho_2 = r$ gives
\[
  \frac{d}{dr}\mean{\w}(r) = -\frac{1}{2\pi r}\int_{S_r} \omega\,e_\theta\,ds,
\]
and taking the inner product with $\mean{\w}(r)$ yields
\begin{equation}\label{eq:mean-sq-prime}
  \frac{d}{dr}\!\left(\frac{1}{2}|\mean{\w}(r)|^2\right) = \mean{\w}(r)\cdot\frac{d}{dr}\mean{\w}(r)
  = -\frac{1}{2\pi r}\int_{S_r} \omega\,\bigl(\mean{\w}(r)\cdot e_\theta\bigr)\,ds.
\end{equation}
Subtracting \eqref{eq:mean-sq-prime} from \eqref{eq:Phi-prime} and noting that $\mean{\Phi}(r) - \frac{1}{2}|\mean{\w}(r)|^2 = \mean{p}(r) + \frac{1}{2}\mean{|\w|^2}(r) - \frac{1}{2}|\mean{\w}(r)|^2 = \widetilde{p}(r)$ proves \eqref{eq:p-prime}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pressure}]
\textbf{Part~(i).} By standard interior regularity for the two-dimensional stationary Navier--Stokes system, $(\w,p) \in C^\infty(\Om_{r_1,r_2})$. For every $r \in (r_1,r_2)$, the function $\theta \mapsto \w(re^{i\theta}) - \mean{\w}(r)$ has zero mean on $[0,2\pi]$. By Wirtinger's inequality on $S_r$,
\[
  \left(\int_{S_r} |\w - \mean{\w}(r)|^2\,ds\right)^{\!1/2}
  \le r \left(\int_{S_r} |\partial_\tau \w|^2\,ds\right)^{\!1/2}
  \le r \left(\int_{S_r} |\nabla \w|^2\,ds\right)^{\!1/2}.
\]
Applying Cauchy--Schwarz to \eqref{eq:p-prime} gives
\[
  |\widetilde{p}'(r)|
  \le \frac{1}{2\pi r}\left(\int_{S_r}\omega^2\,ds\right)^{\!1/2} \left(\int_{S_r}|\w-\mean{\w}(r)|^2\,ds\right)^{\!1/2}
  \le \frac{1}{2\pi}\left(\int_{S_r}\omega^2\,ds\right)^{\!1/2} \left(\int_{S_r}|\nabla\w|^2\,ds\right)^{\!1/2}.
\]
Integrating over $r \in (r_1,r_2)$ and applying Cauchy--Schwarz once more in $r$, we obtain
\[
  \int_{r_1}^{r_2} |\widetilde{p}'(r)|\,dr
  \le \frac{1}{2\pi} \left(\int_{r_1}^{r_2}\int_{S_r}\omega^2\,ds\,dr\right)^{\!1/2}
      \left(\int_{r_1}^{r_2}\int_{S_r}|\nabla\w|^2\,ds\,dr\right)^{\!1/2}
  = \frac{1}{2\pi}\sqrt{D_\omega D} < \infty.
\]
Thus $\widetilde{p} \in W^{1,1}(r_1,r_2) \hookrightarrow C([r_1,r_2])$, and integrating \eqref{eq:p-prime} over $[\rho_1,\rho_2] \subset [r_1,r_2]$ yields both \eqref{eq:p-identity} and \eqref{eq:p-bound}.

\medskip
\noindent\textbf{Part~(ii) (Sharpness of $\sqrt{D_\omega D}$).}
We use the monkey-saddle strain $\psi_A = \RePart z^3 = r^3\cos 3\theta$, $\varphi_A = \ImPart z^3$, $\whA = \nabla^\perp\psi_A = \nabla\varphi_A = -3iz^2$ in $B_1$, together with the $\alpha$-independent existence theorem \cite[Theorem~9]{KZ26a} (with universal constants $C_* \le \frac{1}{2}$ and $C_{**} > 0$) and the weighted freezing estimate \cite[Lemma~14]{KZ26b}. Fix a smooth nonzero function $g \in C_c^\infty(\frac{1}{16}, \frac{1}{4})$ with $g \ge 0$ and $\int_{1/16}^{1/4} g(t)\,dt = 1$. On the sector $S = \{0 < r < 1, |\theta| < \pi/6\}$, set $\sigma_g(z) := g(\psi_A(z))$ for $z \in S$ and $\sigma_g(z) := 0$ for $z \in B_1\setminus S$. Since $\supp g \subset [\frac{1}{16},\frac{1}{4}]$, we have $\sigma_g \in C^\infty(\overline{B}_1)$ and $\whA\cdot\nabla\sigma_g \equiv 0$. Normalize $\omega_1 := \beta\,\sigma_g$ with $\beta > 0$ chosen so that $\|\omega_1\|_{L^2(B_1)} = C_*$. Because $g$ is fixed independently of $\alpha$, the quantity $M := \|\omega_1\|_{L^4(B_1)} + \|\nabla\omega_1\|_{L^2(B_1)}$ is a fixed positive constant independent of $\alpha$.

For every $\alpha > 0$, \cite[Theorem~9]{KZ26a} and \cite[Lemma~12]{KZ26b} produce a solution $(\w_\alpha, p_\alpha)$ of \eqref{eq:NS} in $B_1$ with $\w_\alpha = \alpha\whA + \w_{B,\alpha} \in C^\infty(B_1)\cap C(\overline{B}_1)$ and vorticity $\omega_\alpha = \omega_1 + \tilde{\omega}_\alpha$, where $\tilde{\omega}_\alpha \in H_0^1(B_1)$ satisfies (by \cite[Lemma~14]{KZ26b})
\begin{equation}\label{eq:fixed-freeze}
  \|\tilde{\omega}_\alpha\|_{L^4(B_1)} \le C_1, \qquad
  \|r^2 \tilde{\omega}_\alpha\|_{L^2(B_1)} \le C_1 \alpha^{-1/2},
\end{equation}
with $C_1$ independent of $\alpha$. Splitting $B_1 = B_\delta \cup (B_1\setminus B_\delta)$ with $\delta = \alpha^{-1/6}$, H\"older's inequality gives
\begin{equation}\label{eq:tilde-L2-decay}
  \|\tilde{\omega}_\alpha\|_{L^2(B_1)} \le \pi^{1/4}\delta^{1/2}\|\tilde{\omega}_\alpha\|_{L^4} + \delta^{-2}\|r^2\tilde{\omega}_\alpha\|_{L^2} \le C_2\bigl(\alpha^{-1/12} + \alpha^{-1/6}\bigr) \longrightarrow 0
\end{equation}
as $\alpha \to \infty$, and similarly
\begin{equation}\label{eq:tilde-r-decay}
  \int_{B_1} r|\tilde{\omega}_\alpha|\,dz
  \le \int_{B_\delta} r|\tilde{\omega}_\alpha| + \int_{B_1\setminus B_\delta} \frac{|r^2\tilde{\omega}_\alpha|}{r}
  \le C_3\bigl(\delta^{5/2} + \delta^{-1}\alpha^{-1/2}\bigr) \le C_4 \alpha^{-1/3}.
\end{equation}
Consequently, for all sufficiently large $\alpha \ge \alpha_0$, we have $\frac{1}{2}C_*^2 \le D_{\omega,\alpha} = \|\omega_\alpha\|_{L^2}^2 \le 2C_*^2 \le 1$ and $5\sqrt{\pi}\alpha \le \sqrt{D_\alpha} \le 7\sqrt{\pi}\alpha$ (using $\|\nabla\whA\|_{L^2(B_1)} = 6\sqrt{\pi}$ and $\|\nabla\w_{B,\alpha}\|_{L^2} = \|\omega_\alpha\|_{L^2} \le 1$).

Now evaluate $\widetilde{p}_\alpha(1) - \widetilde{p}_\alpha(0)$ using \eqref{eq:p-identity} on $\Om_{\rho,1}$ and letting $\rho \downarrow 0$ (since $\w_\alpha \in C(\overline{B}_1)$ and $\widetilde{p}_\alpha \in C([0,1])$):
\[
  \widetilde{p}_\alpha(1) - \widetilde{p}_\alpha(0)
  = -\frac{1}{2\pi}\int_{B_1} \frac{\omega_\alpha\bigl((\w_\alpha - \mean{\w}_\alpha(r))\cdot e_\theta\bigr)}{r}\,dz.
\]
Because $\whA$ is harmonic in $B_1$ with $\whA(0) = 0$, we have $\mean{\whA}(r) = 0$ for all $r \in [0,1]$. Moreover, in polar coordinates $\whA = \nabla^\perp(r^3\cos 3\theta)$ has tangential component $\whA\cdot e_\theta = \partial_r(r^3\cos 3\theta) = 3r^2\cos 3\theta$. Decomposing $\omega_\alpha = \omega_1 + \tilde{\omega}_\alpha$ and $\w_\alpha - \mean{\w}_\alpha = \alpha\whA + (\w_{B,\alpha} - \mean{\w}_{B,\alpha})$, we write
\[
  -2\pi\bigl(\widetilde{p}_\alpha(1) - \widetilde{p}_\alpha(0)\bigr) = I_{\mathrm{main}} + I_{\mathrm{err},1} + I_{\mathrm{err},2},
\]
where:
\begin{itemize}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item For the main term, change variables via $(t,\theta) \mapsto (t/\cos 3\theta)^{1/3}e^{i\theta}$ on $S$, where $dx\,dy = \frac{1}{3}t^{-1/3}(\cos 3\theta)^{-2/3}\,dt\,d\theta$ and $r = t^{1/3}(\cos 3\theta)^{-1/3}$. The powers of $t$ and $\cos 3\theta$ cancel identically:
  \[
    r\cos 3\theta\,dx\,dy = \frac{1}{3}\,dt\,d\theta.
  \]
  Hence, with $\Theta(t) = \frac{1}{3}\arccos t \ge \frac{2}{5}$ on $(0,\frac{1}{4}]$ (since $\cos\frac{6}{5} > \frac{1}{4}$),
  \[
    I_{\mathrm{main}}
    := \alpha \int_S \frac{\omega_1 (3r^2\cos 3\theta)}{r}\,dz
    = \alpha\beta \int_{1/16}^{1/4} g(t)\cdot 2\Theta(t)\,dt
    \ge \frac{4}{5}\,\alpha\beta.
  \]
  \item For the frozen-vorticity error, \eqref{eq:tilde-r-decay} gives
  \[
    |I_{\mathrm{err},1}|
    := \left|\alpha\int_{B_1}\frac{\tilde{\omega}_\alpha (3r^2\cos 3\theta)}{r}\,dz\right|
    \le 3\alpha \int_{B_1} r|\tilde{\omega}_\alpha|\,dz
    \le 3 C_4 \alpha^{2/3} = o(\alpha).
  \]
  \item For the self-induced velocity error, Wirtinger's inequality on each $S_r$ (as in Part~(i)) gives
  \[
    |I_{\mathrm{err},2}|
    := \left|\int_{B_1}\frac{\omega_\alpha\bigl((\w_{B,\alpha}-\mean{\w}_{B,\alpha}(r))\cdot e_\theta\bigr)}{r}\,dz\right|
    \le \|\omega_\alpha\|_{L^2}\|\nabla\w_{B,\alpha}\|_{L^2} = D_{\omega,\alpha} \le 1.
  \]
\end{itemize}
Therefore, for all $\alpha \ge \alpha_0$ sufficiently large, $|\widetilde{p}_\alpha(1) - \widetilde{p}_\alpha(0)| \ge \frac{\beta}{4\pi}\alpha \ge c\sqrt{D_{\omega,\alpha} D_\alpha}$, proving \eqref{eq:p-sharp}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:asymptotic}]
For~(i), the uniform convergence of $\w_k$ to constants on the two boundary circles makes both circle-wise variances tend to zero. By Theorem~\ref{thm:pressure}(i),
\begin{align*}
  |\mean{p}_k(r_{2k}) - \mean{p}_k(r_{1k})|
  &= |\widetilde{p}_k(r_{2k}) - \widetilde{p}_k(r_{1k})| + o(1)\\
  &\le \frac{1}{2\pi}\sqrt{D_{\omega,k}D_k} + o(1).
\end{align*}
Taking the upper limit gives~(i).

For~(ii), the bound $|\w_0 - \w_\infty| \le C D_*/m$ is the second basic estimate \cite[Proposition~14]{KR23}. For the second entry of the minimum, since $m > 0$ and $r_{1k} \to \infty$, we have $m_k = \max_{[r_{1k},r_{2k}]}|\mean{\w}_k| \ge \frac{1}{2}m$ for large $k$, so $\mu_k = (r_{1k}m_k)^{-1} \to 0$. Applying Theorem~\ref{thm:annulus} to $\w_k$ on $\Om_{r_{1k},r_{2k}}$ yields
\[
  |\mean{\w}_k(r_{2k}) - \mean{\w}_k(r_{1k})|
  \le C\sqrt{\left[\ln\!\left(2 + \frac{D_k}{D_{\omega,k}}\right) + \ln(2 + \mu_k)\right] D_{\omega,k}}.
\]
If $D_{\omega,*}>0$, passing to the limit and absorbing the bounded term $\ln(2+\mu_k)$ into the constant gives
\[
  |\w_0 - \w_\infty| \le C\sqrt{\ln\!\left(2+\frac{D_*}{D_{\omega,*}}\right)D_{\omega,*}}.
\]
If $D_{\omega,*}=0$, use the zero-vorticity convention for terms with $D_{\omega,k}=0$. For the remaining terms, $D_k$ is bounded and $t\ln(2+B/t)\to 0$ as $t\downarrow 0$ for any fixed upper bound $B$ on $D_k$. The right-hand side tends to zero, so $\w_0=\w_\infty$.
\end{proof}

\begin{remark}[Non-vacuousness of $D_{\omega,*}=0 < D_*$]\label{rem:boundary-layer}
Under the hypotheses of Corollary~\ref{cor:asymptotic}, it is genuinely possible to have $D_{\omega,*} = 0$ while $D_* > 0$. Indeed, take the exact irrotational solution (in complex notation)
\[
  \w_k(z) = \w_0 + \varepsilon_k \left(\frac{r_{1k}}{z}\right)^{\!N_k},
  \qquad \varepsilon_k = k^{-1/2}, \quad N_k = k, \quad p_k = -\frac{1}{2}|\w_k|^2.
\]
Then $\omega_k \equiv 0$ ($D_{\omega,k} = 0$), $\max_{S_{r_{1k}}}|\w_k - \w_0| = \varepsilon_k \to 0$, $\max_{S_{r_{2k}}}|\w_k - \w_0| = \varepsilon_k(r_{1k}/r_{2k})^{N_k} \to 0$, yet $D_k = 2\pi N_k \varepsilon_k^2\bigl(1-(r_{1k}/r_{2k})^{2N_k}\bigr) \to 2\pi > 0$. Thus high-frequency harmonic boundary layers near $S_{r_{1k}}$ can carry $O(1)$ Dirichlet energy with vanishing vorticity, and Corollary~\ref{cor:asymptotic} strictly improves both Gilbarg--Weinberger's pressure bound and the second basic estimate in this regime.
\end{remark}

\section{Sharpness constructions}

Fix an integer $n \ge 3$. Consider the $n$-fold harmonic saddle and its conjugate potential:
\[
  \psi_A^{(n)}(z) := \RePart z^n = r^n \cos(n\theta), \qquad
  \varphi_A^{(n)}(z) := \ImPart z^n = r^n \sin(n\theta), \qquad
  \whA^{(n)} := \nabla^\perp \psi_A^{(n)} = \nabla \varphi_A^{(n)}.
\]
In complex notation $\whA^{(n)}(z) = -i n z^{n-1}$. Since $|\nabla \whA^{(n)}|^2 = 2|\partial_z(-in z^{n-1})|^2 = 2n^2(n-1)^2 r^{2n-4}$, integrating over $B_1$ gives the exact constants
\begin{equation}\label{eq:n-constants}
  |\whA^{(n)}| = n r^{n-1}, \quad
  \|\whA^{(n)}\|_{L^\infty} = n, \quad
  \|\varphi_A^{(n)}\|_{L^\infty} = 1, \quad
  K_A^{(n)} = n+1, \quad
  \|\nabla\whA^{(n)}\|_{L^2} = n\sqrt{2\pi(n-1)}.
\end{equation}
Let $S_n := \{z = re^{i\theta} : 0 < r < 1,\, |\theta| < \frac{\pi}{2n}\}$ be the symmetric sector where $\psi_A^{(n)} > 0$. For any measurable $f : \R \to [0,\infty)$, define $\sigma_{n,f}(z) := f(\psi_A^{(n)}(z))$ on $S_n$ and $\sigma_{n,f}(z) := 0$ on $B_1 \setminus S_n$. Recall $\mathcal{I}(g) := \int_{B_1} g(z) z^\perp |z|^{-2}\,dz$.

\begin{lemma}[Geometry of the $n$-fold saddle]\label{lem:n-geom}
Let $n \ge 3$ and let $f : \R \to [0,\infty)$ be bounded and measurable with $\supp f \subset [t_0, \frac{1}{4}]$ for some $t_0 \in (0,\frac{1}{4})$. Put
\[
  J_2^{(n)} := \int_0^{1/4} f(t)^2 t^{\frac{2}{n}-1}\,dt, \qquad
  J_1^{(n)} := \int_0^{1/4} f(t) t^{\frac{1}{n}-1}\,dt.
\]
Then
\begin{align}
  \frac{12}{5n^2}\,J_2^{(n)} &\le \|\sigma_{n,f}\|_{L^2(B_1)}^2 \le \frac{\pi}{n(n-2)}\,J_2^{(n)}, \label{eq:n-L2}\\
  \frac{12\cos(\pi/(2n))}{5n^2}\,J_1^{(n)} &\le |\mathcal{I}(\sigma_{n,f})| \le \frac{\pi}{n(n-1)}\,J_1^{(n)}. \label{eq:n-I}
\end{align}
\end{lemma}

\begin{proof}
The map $(t,\theta) \mapsto z = (t/\cos n\theta)^{1/n} e^{i\theta}$ is a smooth diffeomorphism of $(0,\infty)\times(-\frac{\pi}{2n},\frac{\pi}{2n})$ onto $\{z\neq 0 : |\arg z| < \frac{\pi}{2n}\}$. Since $r = (t/\cos n\theta)^{1/n}$, we have $r\,\partial_t r = \frac{1}{n} t^{\frac{2}{n}-1}(\cos n\theta)^{-\frac{2}{n}}$, so
\[
  dx\,dy = \frac{1}{n}\,t^{\frac{2}{n}-1}(\cos n\theta)^{-\frac{2}{n}}\,dt\,d\theta.
\]
The preimage of $S_n$ is $\{0 < t < 1,\, |\theta| < \Theta_n(t)\}$ with $\Theta_n(t) = \frac{1}{n}\arccos t$. For $0 < \beta < 1$, define
\[
  G_\beta^{(n)}(t) := \int_{-\Theta_n(t)}^{\Theta_n(t)} (\cos n\theta)^{-\beta}\,d\theta
  = \frac{2}{n}\int_0^{\arccos t} (\cos u)^{-\beta}\,du.
\]
For $0 < t \le \frac{1}{4}$, we have $\arccos t \ge \arccos(\frac{1}{4}) > \frac{6}{5}$ (since $\cos\frac{6}{5} > \frac{1}{4}$). Using $(\cos u)^{-\beta} \ge 1$ below and the concavity bound $\cos u \ge 1 - \frac{2u}{\pi}$ on $[0,\frac{\pi}{2}]$ above yields
\begin{equation}\label{eq:Gn-bounds}
  \frac{12}{5n} \le G_\beta^{(n)}(t) \le \frac{2}{n}\int_0^{\pi/2}\left(1 - \frac{2u}{\pi}\right)^{-\beta}du = \frac{\pi}{n(1-\beta)}.
\end{equation}
Now
\[
  \|\sigma_{n,f}\|_{L^2(B_1)}^2 = \frac{1}{n}\int_0^{1/4} f(t)^2 t^{\frac{2}{n}-1} G_{2/n}^{(n)}(t)\,dt.
\]
Since $n \ge 3$, we have $\beta = \frac{2}{n} \in (0,1)$ and $1-\beta = \frac{n-2}{n}$, so \eqref{eq:Gn-bounds} yields \eqref{eq:n-L2}.

For \eqref{eq:n-I}, $\sigma_{n,f}$ is even in $y$ because $\psi_A^{(n)}(x,-y) = \psi_A^{(n)}(x,y)$ and $S_n$ is symmetric. Writing $z^\perp/|z|^2 = (-\sin\theta,\cos\theta)/r$, the first component of $\mathcal{I}(\sigma_{n,f})$ vanishes and
\[
  |\mathcal{I}(\sigma_{n,f})| = \int_{S_n} \frac{\sigma_{n,f}\cos\theta}{r}\,dz, \qquad \cos\theta \in \left[\cos\frac{\pi}{2n},\,1\right] \text{ on } S_n.
\]
Since $r^{-1} = t^{-1/n}(\cos n\theta)^{1/n}$, we obtain
\[
  \int_{S_n} \frac{\sigma_{n,f}}{r}\,dz = \frac{1}{n}\int_0^{1/4} f(t) t^{\frac{1}{n}-1} G_{1/n}^{(n)}(t)\,dt,
\]
and \eqref{eq:Gn-bounds} with $\beta = \frac{1}{n}$ gives \eqref{eq:n-I}.
\end{proof}

Fix a smooth cutoff $\chi \in C^\infty(\R)$ with $0 \le \chi \le 1$, $\chi = 0$ on $(-\infty,1]$, $\chi = 1$ on $[2,\infty)$, and $0 \le \chi' \le 2$.

\begin{lemma}[Profile function for order $n \ge 3$]\label{lem:n-profile}
Let $n \ge 3$, $0 < t_0 \le 2^{-8}$, $L := \ln(1/t_0)$, and define
\[
  f_n(t) := \chi\!\left(\frac{t}{t_0}\right)\bigl(1 - \chi(8t)\bigr)\,t^{-1/n} \quad (t > 0), \qquad f_n(t) := 0 \quad (t \le 0).
\]
Then:
\begin{enumerate}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[\emph{(a)}] $f_n \in C^\infty(\R)$, $\supp f_n \subset [t_0,\frac{1}{4}]$, $0 \le f_n(t) \le t^{-1/n}$, $f_n(t) = t^{-1/n}$ on $[2t_0,\frac{1}{8}]$, and $|f_n'(t)| \le 3 t_0^{-1-1/n}$;
  \item[\emph{(b)}] $\frac{1}{2}L \le J_1^{(n)} \le L$ and $\frac{1}{2}L \le J_2^{(n)} \le L$;
  \item[\emph{(c)}] $\sigma_{n,f_n} \in C^\infty(\overline{B}_1)$, $\whA^{(n)}\cdot\nabla\sigma_{n,f_n} \equiv 0$, $\|\sigma_{n,f_n}\|_{L^\infty} \le t_0^{-1/n}$, $\|\nabla\sigma_{n,f_n}\|_{L^\infty} \le 3n\,t_0^{-1-1/n}$, and $\sigma_{n,f_n} \equiv 0$ on $B_{t_0^{1/n}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Differentiating $f_n$ produces three terms bounded respectively by $2t_0^{-1-1/n}$ (on $[t_0,2t_0]$), $16 \cdot 8^{1/n} \le 32$ (on $[\frac{1}{8},\frac{1}{4}]$), and $\frac{1}{n}t_0^{-1-1/n}$ (on $[t_0,\frac{1}{4}]$). Since $t_0 \le 2^{-8}$ implies $2t_0^{-1-1/n} \ge 2\cdot 2^8 = 512 > 32$ and the first two supports are disjoint, $|f_n'| \le (2 + \frac{1}{n})t_0^{-1-1/n} \le 3t_0^{-1-1/n}$.

(b) Both $f_n^2 t^{\frac{2}{n}-1}$ and $f_n t^{\frac{1}{n}-1}$ are bounded by $t^{-1}\mathbf{1}_{[t_0,1/4]}$ and equal $t^{-1}$ on $[2t_0,\frac{1}{8}]$, so $J_i^{(n)} \in [\ln\frac{1}{16t_0}, \ln\frac{1}{4t_0}] \subset [\frac{L}{2}, L]$ using $L \ge \ln 256 = 2\ln 16$.

(c) Smoothness across $\partial S_n$ follows as in \cite[Lemma~18(c)]{KZ26b}, since $\psi_A^{(n)} = 0$ on $\partial S_n$ and $f_n = 0$ on $(-\infty,t_0]$. On $S_n$, $|\nabla\psi_A^{(n)}| = nr^{n-1} \le n$, giving $\|\nabla\sigma_{n,f_n}\|_{L^\infty} \le 3n t_0^{-1-1/n}$ and $\whA^{(n)}\cdot\nabla\sigma_{n,f_n} = 0$. Finally, on $B_{t_0^{1/n}}$ we have $\psi_A^{(n)}(z) = r^n\cos(n\theta) < t_0$, so $\sigma_{n,f_n} \equiv 0$ on $B_{t_0^{1/n}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiharmonic}]
Fix $n \ge 3$, let $0 < t_0 \le 2^{-8}$, $L = \ln(1/t_0)$, and recall $C_* \le \frac{1}{2}$ from \cite[Theorem~9]{KZ26a}. Set
\[
  a_n := C_*\sqrt{\frac{n(n-2)}{\pi}}, \qquad \omega_1 := a_n L^{-1/2} \sigma_{n,f_n}.
\]
By Lemma~\ref{lem:n-geom} and Lemma~\ref{lem:n-profile}(b),
\begin{equation}\label{eq:w1-bounds-n}
  \frac{6(n-2)}{5\pi n}\,C_*^2 \le \|\omega_1\|_{L^2(B_1)}^2 \le C_*^2,
  \qquad
  |\mathcal{I}(\omega_1)| \ge \frac{6 a_n \cos(\pi/(2n))}{5n^2}\,L^{1/2}.
\end{equation}
Using Lemma~\ref{lem:n-profile}(c) and $L \ge 1$, the quantity $M := \|\omega_1\|_{L^4(B_1)} + \|\nabla\omega_1\|_{L^2(B_1)}$ satisfies $M \le K_1(n)\,t_0^{-1-1/n}$ for a constant $K_1(n)$ depending only on $n$.

Choose the strain amplitude $\alpha := t_0^{-8n}$, and let $\omega = \omega_1 + \tilde{\omega}$ and $\w = \alpha\whA^{(n)} + \wB$ be the exact solution of \eqref{eq:NS} in $B_1$ given by \cite[Theorem~9]{KZ26a} and \cite[Lemma~12]{KZ26b}. By \cite[Lemma~14]{KZ26b} and \eqref{eq:n-constants},
\[
  n^2 \int_{B_1} r^{2n-2}\tilde{\omega}^2 = \int_{B_1} |\whA^{(n)}|^2\tilde{\omega}^2
  \le \frac{C}{\alpha} K_A^{(n)} M^2(1+M)
  \le K_2(n)\, t_0^{8n - 3 - 3/n},
\]
whence $\|r^{n-1}\tilde{\omega}\|_{L^2(B_1)} \le K_3(n)\,t_0^{4n - \frac{3}{2} - \frac{3}{2n}}$ and $\|\tilde{\omega}\|_{L^4(B_1)} \le K_3(n)\,t_0^{-1-1/n}$.

Split $B_1 = B_\delta \cup (B_1\setminus B_\delta)$ with $\delta := t_0^4$. Since $\|r^{-1}\|_{L^{4/3}(B_\delta)} = (3\pi)^{3/4}\delta^{1/2}$ and $\|r^{-n}\|_{L^2(B_1\setminus B_\delta)} \le \sqrt{\frac{\pi}{n-1}}\,\delta^{-(n-1)}$, H\"older's inequality yields
\begin{align}
  \|\tilde{\omega}\|_{L^2(B_1)} + \int_{B_1}\frac{|\tilde{\omega}(z)|}{|z|}\,dz
  &\le \bigl(\pi^{1/4} + (3\pi)^{3/4}\bigr)\delta^{1/2}\|\tilde{\omega}\|_{L^4}
     + \left(1 + \sqrt{\frac{\pi}{n-1}}\right)\delta^{-(n-1)}\|r^{n-1}\tilde{\omega}\|_{L^2} \nonumber\\
  &\le K_4(n)\left(t_0^{1 - \frac{1}{n}} + t_0^{\frac{5}{2} - \frac{3}{2n}}\right)
   \le 2 K_4(n)\,t_0^{2/3}, \label{eq:unsigned-err}
\end{align}
where we used $1 - \frac{1}{n} \ge \frac{2}{3}$ and $\frac{5}{2} - \frac{3}{2n} \ge 2$ for all $n \ge 3$.

Fix $\tau_n \in (0, 2^{-8}]$ small enough that for all $t_0 \in (0,\tau_n]$,
\begin{align*}
  2K_4(n)\,t_0^{2/3} &\le \frac{1}{2}\sqrt{\frac{6(n-2)}{5\pi n}}\,C_*, \\
  2K_4(n)\,t_0^{2/3} &\le \frac{3 a_n \cos(\pi/(2n))}{5n^2}, \\
  \ln\!\left(2 + \frac{80\pi^2 n^3(n-1)}{3(n-2)C_*^2}\,t_0^{-16n}\right) &\le (16n + 1)L.
\end{align*}
Now let $t_0 \in (0,\tau_n]$ and let $r_1 \in [0, t_0^{1/n}]$ be arbitrary. By Lemma~\ref{lem:n-profile}(c), $\omega_1 \equiv 0$ on $B_{r_1}$, so $\|\omega_1\|_{L^2(\Om_{r_1,1})} = \|\omega_1\|_{L^2(B_1)}$ and $\int_{\Om_{r_1,1}} \omega_1 z^\perp |z|^{-2}\,dz = \mathcal{I}(\omega_1)$. Moreover, $\|\tilde{\omega}\|_{L^2(\Om_{r_1,1})} \le \|\tilde{\omega}\|_{L^2(B_1)}$ and $\bigl|\int_{\Om_{r_1,1}}\tilde{\omega} z^\perp |z|^{-2}\,dz\bigr| \le \int_{B_1} |\tilde{\omega}(z)||z|^{-1}\,dz$, both controlled by \eqref{eq:unsigned-err}. Consequently:
\begin{enumerate}
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item From \eqref{eq:w1-bounds-n} and \eqref{eq:unsigned-err},
  \[
    \frac{3(n-2)}{10\pi n}\,C_*^2 \le D_\omega(r_1,1) = \|\omega\|_{L^2(\Om_{r_1,1})}^2 \le (2C_*)^2 \le 1.
  \]
  \item Since $r_1^{2n-2} \le t_0^{2 - 2/n} \le 2^{-32/3} < \frac{1}{2}$,
  \[
    \pi n^2(n-1) \le \int_{\Om_{r_1,1}} |\nabla\whA^{(n)}|^2 = 2\pi n^2(n-1)\bigl(1 - r_1^{2n-2}\bigr) \le 2\pi n^2(n-1).
  \]
  Since $\|\nabla\wB\|_{L^2(\Om_{r_1,1})} \le \|\omega\|_{L^2(B_1)} \le 1 \ll \alpha$, we obtain
  \[
    \frac{\pi n^2(n-1)}{2}\,\alpha^2 \le D(r_1,1) \le 8\pi n^2(n-1)\,\alpha^2,
  \]
  and hence
  \[
    \frac{\pi n^2(n-1)}{2}\,t_0^{-16n}
    \le \frac{D(r_1,1)}{D_\omega(r_1,1)}
    \le \frac{80\pi^2 n^3(n-1)}{3(n-2)C_*^2}\,t_0^{-16n},
    \qquad
    \ln\!\left(2 + \frac{D(r_1,1)}{D_\omega(r_1,1)}\right) \le (16n+1)L.
  \]
  \item By \eqref{eq:vort-mean}, \eqref{eq:w1-bounds-n}, and \eqref{eq:unsigned-err} (with $L \ge 1$),
  \[
    |\mean{\w}(1) - \mean{\w}(r_1)|
    \ge \frac{1}{2\pi}\left(|\mathcal{I}(\omega_1)| - \int_{B_1}\frac{|\tilde{\omega}|}{r}\right)
    \ge \frac{3 a_n \cos(\pi/(2n))}{10\pi n^2}\,L^{1/2}.
  \]
  Comparing with $\sqrt{\ln(2 + D(r_1,1)/D_\omega(r_1,1))\,D_\omega(r_1,1)} \le 2C_*\sqrt{(16n+1)L}$ and substituting $a_n/C_* = \sqrt{n(n-2)/\pi}$ yields \eqref{eq:multi-sharp} with $c_n$ as in \eqref{eq:cn-explicit}. For $n=3$, $c_3 = \frac{3(\sqrt{3}/2)}{20\pi^{3/2}\cdot 3\sqrt{3}\cdot 7} = (280\pi^{3/2})^{-1}$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Dependence of the lower bound on harmonic order]
The explicit lower-bound constant $c_n$ in \eqref{eq:cn-explicit} is of order $n^{-3/2}$ as $n\to\infty$. This is the constant obtained from the construction on one sector.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:additive-sharp}]
First, suppose \eqref{eq:no-weaken-1} holds with some universal constant $C$. Apply it to the family $\w_{3,t_0}$ of Theorem~\ref{thm:multiharmonic} on the annulus $\Om_{r_1,1}$ with $r_1 := t_0^{1/3}$ as $t_0 \to 0^+$. Because $\whA^{(3)}$ is harmonic with $\whA^{(3)}(0) = 0$ and $\mean{\wB}(1) = 0$ by \cite[Lemma~10(d)]{KZ26b}, we have $\mean{\w}_{3,t_0}(1) = 0$. Hence by \eqref{eq:multi-sharp},
\[
  m = \max_{r\in[r_1,1]} |\mean{\w}_{3,t_0}(r)| \ge |\mean{\w}_{3,t_0}(r_1)| \ge c_3 \sqrt{\ln(2 + s)\,D_\omega(r_1,1)} \ge c' L^{1/2},
\]
where $s := D(r_1,1)/D_\omega(r_1,1) \ge 9\pi t_0^{-48}$. Therefore
\[
  \mu = \frac{1}{r_1 m} \le (c')^{-1} t_0^{-1/3} L^{-1/2},
  \qquad
  \frac{\mu}{\sqrt{2 + s}} \le C' t_0^{24 - 1/3} L^{-1/2} \longrightarrow 0 \quad (t_0 \to 0^+).
\]
Thus $\ln(2 + \mu/\sqrt{2+s}) \to \ln 2$, and \eqref{eq:no-weaken-1} together with \eqref{eq:multi-sharp} gives $c_3^2 \ln(2+s) \le C^2(\Lambda(2+s) + \ln 2 + o(1))$, contradicting $\Lambda(s)/\ln s \to 0$.

Second, suppose \eqref{eq:no-weaken-2} holds with some universal constant $C$. Korobkov and Zhuang \cite[Section~6, Question~(Q1)]{KZ26b} already identify the obstacle-flow example as realizing the annular logarithm. To compare it with the refined argument in \eqref{eq:annulus-sharp}, consider the classical Finn--Smith exterior solution $\w_\lambda$ of \eqref{eq:NS} outside the unit disk $B_1$ with no-slip boundary condition $\w_\lambda|_{S_1} = 0$ and small limit velocity $\mathbf{w}_\infty = (\lambda, 0)$, $\lambda \to 0^+$ \cite{FS67,KR21}. It satisfies $\int_{\R^2\setminus B_1} |\nabla\w_\lambda|^2 \le C_0 \lambda^2 / \ln(2 + \lambda^{-1})$ and $\w_\lambda(z) \to \mathbf{w}_\infty$ uniformly as $|z|\to\infty$. Moreover, by the null-Lagrangian identity $|\nabla\w|^2 - \omega^2 = 2\dv(u\nabla^\perp v)$ and $\w_\lambda|_{S_1} = 0$, we have $\int_{\R^2\setminus B_1}|\omega_\lambda|^2 = \int_{\R^2\setminus B_1}|\nabla\w_\lambda|^2$. Choosing $R = R(\lambda)$ sufficiently large so that $|\mean{\w}_\lambda(R) - \mathbf{w}_\infty| \le \frac{1}{4}\lambda$ and $D(1,R)/D_\omega(1,R) \in [\frac12,2]$, we have on $\Om_{1,R}$:
\[
  |\mean{\w}_\lambda(R) - \mean{\w}_\lambda(1)| \ge \frac{3}{4}\lambda, \qquad
  \frac{1}{2} \le \frac{D(1,R)}{D_\omega(1,R)} \le 2, \qquad
  m \asymp \lambda, \qquad
  \mu = \frac{1}{1\cdot m} \asymp \lambda^{-1} \to \infty.
\]
Hence $\ln(2 + D/D_\omega) \le \ln 4$, while $s_\lambda := 2+\mu/\sqrt{2+D/D_\omega} \asymp \lambda^{-1}$. Since $\Lambda(s_\lambda)=o(\ln(2+\lambda^{-1}))$, \eqref{eq:no-weaken-2} yields
\[
  \frac{9}{16}\lambda^2 \le C^2\Bigl(\ln 4 + \Lambda(s_\lambda)\Bigr)\,\frac{C_0\lambda^2}{\ln(2+\lambda^{-1})},
\]
contradicting $\Lambda(s)/\ln s \to 0$ as $\lambda \to 0^+$.
\end{proof}

\section{Open questions}

The results of this paper clarify the structure of basic estimates for plane steady Navier--Stokes flows in three directions: the annular vorticity estimate is additive rather than multiplicative (Theorem~\ref{thm:annulus}), the Gilbarg--Weinberger pressure estimate admits a sharp geometric-mean vorticity refinement once circle kinetic variance is accounted for (Theorem~\ref{thm:pressure}), and the strain-freezing sharpness mechanism holds for every harmonic order $n \ge 3$ and simultaneously on concentric annuli (Theorem~\ref{thm:multiharmonic}). Two refined open problems naturally emerge:
\begin{enumerate}
  \setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
  \item \emph{Sharpness of the threshold ratio $\mu/\sqrt{2+D/D_\omega}$ in Theorem~\ref{thm:annulus}:} Corollary~\ref{cor:additive-sharp} proves optimality of both terms in \eqref{eq:annulus-sharp} separately. Does there exist a family of annular $D$-solutions with $\mu \to \infty$ and $D/D_\omega \to \infty$ simultaneously satisfying $\mu \gg \sqrt{2+D/D_\omega}$ that saturates the combined regime, or can the second term be further sharpened?
  \item \emph{Linear-in-$D_{\omega,*}$ asymptotic velocity estimate (refined (Q2)):} Corollary~\ref{cor:asymptotic}(ii) yields $|\w_0 - \w_\infty| \le C\min\{D_*/m, \sqrt{\ln(2+D_*/D_{\omega,*})D_{\omega,*}}\}$. When $D_{\omega,*} \ll D_* \ll m^2$, can one improve this to a bound linear in $D_{\omega,*}$ (or $\sqrt{D_{\omega,*}D_*}$), such as $|\w_0 - \w_\infty| \le C\sqrt{D_{\omega,*}D_*}/m$, by combining Theorem~\ref{thm:pressure}(i) with the Euler blow-down analysis of \cite{GKR23}?
\end{enumerate}

\medskip
\noindent\textbf{AI disclosure.} Large language models assisted with manuscript preparation, checks of the mathematical exposition, and LaTeX editing.

\end{document}